\documentclass[11pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{ink}{RGB}{23,58,95}
\definecolor{teal}{RGB}{0,100,92}
\definecolor{wine}{RGB}{125,35,47}
\usepackage[colorlinks=true,linkcolor=wine,citecolor=teal,urlcolor=ink,
 hypertexnames=false,bookmarksopen=true,bookmarksnumbered=true,
 pdftitle={The Minimum Permanent of a Correlation Matrix with Prescribed Least Eigenvalue},
 pdfsubject={Pierce's conjecture and sharp permanent bounds for complex correlation matrices},
 pdfkeywords={permanent, correlation matrix, least eigenvalue, regular simplex, Pierce's conjecture, Bernstein coefficients},
 pdfauthor={Kun He and Wenjie Jian}]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\usepackage{thmtools,thm-restate}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\DeclareMathOperator{\per}{per}
\DeclareMathOperator{\tr}{tr}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\corr}{\mathcal C}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\op}{\mathrm{op}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\inn}[2]{(#1,#2)_0}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\nn}[1]{\lVert #1\rVert_0}
\newcommand{\lo}{\lambda_{\min}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{DOI~\nolinkurl{#1}}}
\allowdisplaybreaks[1]
\title{The Minimum Permanent of a Correlation Matrix\\
       with Prescribed Least Eigenvalue}
\author{\textbf{Kun He}\\[2pt]
  \small Renmin University of China\\
  \small\texttt{hekun2023@ruc.edu.cn}
  \and
  \textbf{Wenjie Jian}\\[2pt]
  \small Beijing Institute of Technology\\
  \small\texttt{1120233310@bit.edu.cn}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Pierce conjectured that a regular simplex minimizes the permanent among singular
correlation matrices, with uniqueness up to diagonal unitary similarity.
We extend Schubr's result through order eight to all orders and determine
the minimum at every prescribed least eigenvalue.
For $n\ge 2$ and $0\le t\le 1$, the unique minimizer up to diagonal unitary
similarity among complex correlation matrices of order $n$ with least eigenvalue
$1-t$ has every off-diagonal entry equal to $-t/(n-1)$.
The spectral parameter makes induction possible because a principal submatrix
of a singular minimizer can be positive definite.
At a singular minimizer we use stationarity to determine the normalized
permanental cofactors and a two-vector Gram matrix to bound the coordinates
of a unit null vector. Summing a second inequality from the same Gram matrix
along one row forces these coordinates to have equal modulus.
The proof includes exact rational certificates for scalar inequalities in
at most four variables.
\end{abstract}

\section{Introduction}\label{sec:intro}

How small can the permanent of a Gram matrix of $n$ unit vectors be if the
vectors are linearly dependent?
For an $n\times n$ matrix $A$ the permanent is
\[
   \per A=\sum_{\pi\in S_n}\prod_{i=1}^n A_{i,\pi(i)}.
\]
A \emph{correlation matrix} is a Hermitian positive semidefinite matrix with
diagonal entries one. We write $\corr_n$ for the set of such matrices over
$\C$. On this set the permanent is real and at least one, with the identity
as the unique minimizer. Linear dependence excludes the identity. Making just
two vectors coincide gives permanent two if the remaining vectors are
orthonormal and orthogonal to this pair. Spreading the dependence over all
vectors can do better.

Let $J=\one\one^*$ denote the all-ones matrix. The unit vectors pointing
from the center of a regular simplex to its vertices have Gram matrix
$(nI-J)/(n-1)$. Pierce conjectured that this matrix minimizes the permanent
on the singular part of $\corr_n$ and that each minimizer is obtained by
changing the phases of these vectors. We use the formulation recorded by
Frenzen and Fischer~\cite[abstract]{FF} and by Schubr~\cite[Conjecture~1.1]{Schubr}.

\subsection{The minimum at a prescribed least eigenvalue}

For $n\ge 2$ and $0\le t\le 1$ put
\begin{equation}\label{eq:model}
 Y_n(t)= I+\frac{t}{n-1}(I-J),\qquad P_n(t)=\per Y_n(t).
\end{equation}
The spectrum of $Y_n(t)$ consists of $1-t$ on $\C\one$ and
$1+t/(n-1)$ on its orthogonal complement. Every $A\in\corr_n$ has trace $n$,
so its least eigenvalue belongs to $[0,1]$. This gives a natural family of
extremal problems that includes the singular case.

\begin{restatable}{theorem}{minimumtheorem}\label{thm:main}
Let $n\ge2$ and $0\le t\le1$. For every complex correlation matrix $A$ of
order $n$ with $\lo(A)=1-t$,
\[
                         \per A\ \ge\ P_n(t).
\]
Equality holds if and only if $A=U Y_n(t) U^*$ for a diagonal unitary matrix $U$.
\end{restatable}

Every term in the permanent is invariant under diagonal unitary conjugation.
Thus the displayed value is attained. In the real case the same statement
holds with $U$ a diagonal sign matrix. Indeed, for $t>0$ all ratios of its
diagonal phases must be real, and for $t=0$ the only feasible matrix is $I$.
In particular we obtain the following conclusion.

\begin{corollary}[Pierce's conjecture]\label{cor:pierce}
For every $n\ge2$, the minimum permanent of a singular matrix in $\corr_n$ is
\[
   P_n(1)=\frac{1}{(n-1)^n}\sum_{j=0}^n(-1)^j\frac{n!}{(n-j)!}\,n^{\,n-j}.
\]
The minimizers are precisely the diagonal unitary conjugates of $(nI-J)/(n-1)$.
\end{corollary}

The formula is the specialization of the rank-one expansion in
\eqref{eq:integral} below. The first four minima, starting at order two, are
$2,3/2,40/27$ and $185/128$. The functions $P_n$ are strictly increasing in
$t$ and strictly decreasing in $n$ for $t>0$. Consequently the same minimum
and equality cases as in \Cref{thm:main} hold under the relaxed condition
$\lo(A)\le 1-t$. In particular the sharp lower bound independent of the
order is $e^t/(1+t)$, as we show in \Cref{sec:conclusion}. For singular
correlation matrices this gives the strict inequality $\per A>e/2$.

There is also a quantitative result for one natural family. A corank-one
orthogonal projection with positive diagonal can be rescaled to have unit
diagonal. On this family we prove a sharp weighted lower bound for the excess
over $P_n(1)$ by a separate symmetrization argument
(\Cref{app:projection}). It uses only the comparison between consecutive orders.

\subsection{Proof overview}\label{sec:overview}

\paragraph{Why keep the least eigenvalue?}
For $n\ge3$, let $A$ minimize the permanent on the singular part of $\corr_n$.
Write $A_{-i}$ for the principal submatrix obtained by deleting index $i$.
If one of these matrices is singular, the block inequality
$\per A\ge\per A_{-i}$ and the conjecture in order $n-1$ give a lower bound
strictly larger than $P_n(1)$. This rules out the very case in which induction
on the singular problem would apply. Even for the simplex, deletion gives
\[
      Y_n(1)_{-i}=Y_{n-1}\bigl(1-1/(n-1)\bigr)\succ0.
\]
The parameter in \Cref{thm:main} allows us to proceed with exactly these
submatrices.

First consider the reverse direction. Given the singular theorem in order $n$
and the full theorem in order $n-1$, minimize
\[
   \frac{\per(I+t(B-I))}{P_n(t)}
\]
over singular $B\in\corr_n$ and $t\in[0,1]$. A value below one must be
attained in the interior of the $t$-interval. At an interior minimum, the
radial derivative and the derivatives tangent to the singular constraint
determine the diagonal cofactors. Deleting the \emph{smallest} coordinate of
a unit null vector then gives a tangent inequality between $P_n$ and $P_{n-1}$
which forces the ratio to be at least one.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 block/.style={draw=ink,rounded corners=2pt,fill=ink!4,inner sep=5pt,
               align=center,minimum height=12mm},
 arrow/.style={->,semithick,color=ink}]
 \node[block] (low) at (0,0) {Orders $n-2,n-1$\\all $t$};
 \node[block] (end) at (4.75,0) {Order $n$\\$t=1$};
 \node[block] (full) at (9.55,0) {Order $n$\\all $t$};
 \draw[arrow] (low) -- node[above,font=\footnotesize] {two deletions} (end);
 \draw[arrow] (end) -- node[above,font=\footnotesize] {radial minimum} (full);
 \draw[arrow] (low.south) -- ++(0,-.55) -| (full.south);
 \node[fill=white,inner sep=2pt,text=teal,font=\footnotesize] at (4.75,-1.15)
    {order $n-1$ after one deletion};
\end{tikzpicture}
\caption{One step of the induction for $n\ge5$. The singular problem uses
both lower orders at positive least eigenvalues. The passage to all $t$ uses
only order $n-1$ and the singular result just proved in order $n$.}
\label{fig:induction}
\end{figure}

\paragraph{What fails at the endpoint.}
The derivative in $t$ need not vanish there. Write $u$ for a unit null vector
of a singular minimizer, and set $p_i=|u_i|^2$. Tangential stationarity still
gives, for a common scalar $\beta$,
\[
   \frac{\per A_{-i}}{\per A}=1-\beta p_i,\qquad
        \beta\le\frac{P_n'(1)}{P_n(1)}.
\]
This upper bound leaves room for the permanent to fall below the conjectured
minimum. We will need more information about the $p_i$.

\paragraph{Two consequences of deleting a pair.}
For $n\ge5$, normalize phases so that $u_i=\sqrt{p_i}>0$. Write $A$ as the Gram matrix of
vectors and represent each vector by multiplication by a linear form $L_i$,
with adjoint $D_i$ in the Fischer inner product. The permanent is the squared
norm of the product of the forms. For $f_{ij}$ equal to the product with
factors $i,j$ removed, consider the two vectors
\[
                     D_i f_{ij},\qquad D_j f_{ij}.
\]
Their Gram determinant bounds the sum of the squared norms of
$D_iD_j f_{ij}$ over a row. A lower bound for the same sum comes from
$\sum_j u_jD_j=0$. Together with the one-deletion bound, these estimates
confine the rescaled coordinates $np_i$ to a short interval. In particular,
the largest is less than two and the smallest is greater than $0.67$.

A different consequence of the same Gram matrix comes from the squared norm of
$u_jD_i f_{ij}-u_iD_j f_{ij}$. With $p=p_i$, $q=p_j$ and
$c=-2\sqrt{pq}\,\operatorname{Re} A_{ij}$ it gives
\begin{equation}\label{eq:preview}
       (p+q+c)\frac{\per A_{-ij}}{\per A}
                  \le p+q-\beta(p-q)^2 .
\end{equation}
The crossed weights produce the square on the right. The Rayleigh quotient of
the remaining coordinates of $u$ bounds $\lo(A_{-ij})$ by
$(p+q-c)/(1-p-q)$. As $c$ increases, the first factor in \eqref{eq:preview}
increases strictly. The inductive lower bound for the second factor is
nondecreasing and stays constant while the Rayleigh quotient exceeds one.

\paragraph{A comparison along one row.}
Choose $i$ with $p_i$ largest. The null equation requires $\sum_{j\ne i} c=2p$.
The reference values $c_*=2pq/(1-1/n)$ have sum $2p(1-p)/(1-1/n)$,
which falls short whenever $p>1/n$. We bound how far each $c$ can exceed
$c_*$ by taking a tangent in \eqref{eq:preview}. An upper chord in the variable
$nq$ then bounds the sum of the corrections using only $\sum_{j\ne i}q=1-p$.
The total correction is strictly smaller than the shortfall. When $p=1/n$
the argument forces equality in every two-deletion Rayleigh quotient, which
also fixes the complex phases.

\subsection{Related work and scope}

\paragraph{Permanent inequalities.}
Lieb's block inequality~\cite[p.~127, Conjecture~8]{Lieb} follows from
his coefficient theorem, for which Djokovi\'c~\cite[Theorem]{Djo} gives a
short proof. Iterating over singleton blocks gives the permanent analogue
of Hadamard's inequality. See also F.~Zhang~\cite[p.~3]{FZ} for the relation
between these bounds. We give the polynomial proof of the block inequality
in \Cref{lem:fischer}.

Grone and Pierce~\cite[abstract]{GP} proved $\per A\ge \norm{A}_F^2/n$
on $\corr_n$, where $\norm{\cdot}_F$ denotes the Frobenius norm. If
$\lo(A)=1-t$, Cauchy--Schwarz on the other $n-1$ eigenvalues gives
$\norm{A}_F^2/n\ge1+t^2/(n-1)$, with equality in this spectral comparison
at $Y_n(t)$. At $n=4$ and $t=1$ the resulting bound $4/3$ falls short of
$40/27$. Pate~\cite{Pate} obtains the sharp bound $n!/2^{n-1}$ when the
matrix is real and has rank at most two. See Wanless~\cite[Theorems~5
and~6, Corollary~5]{Wanless} for these bounds. We give a short illustration
of the rank-two case after \Cref{lem:fischer}.

\paragraph{The singular minimum.}
Frenzen and Fischer~\cite[abstract]{FF} proved that $P_n(1)$ decreases strictly
with $n$. We recover this comparison on the whole interval $0<t\le1$ from
the deletion inequality. Schubr's preprint~\cite[edition~10, Theorem~1.2]{Schubr}
proves the singular conjecture, including uniqueness, for arbitrary complex
correlation matrices in orders three through eight. We use the trace argument
and the four-cycle decomposition of his Lemmas~2.1 and~4.1, giving complete
proofs below. His order-five argument uses a comparison of cycles and
matchings. Order six uses a determinant multiple and a sum of squares. In
orders seven and eight, bordering reduces the problem to matrix polynomial
inequalities for which he gives separate sum-of-squares certificates
\cite[\S\S 6--11]{Schubr}. His Theorem~12.1 also treats normalized projections
in order eight. Our induction starts at order five and uses none of those
certificates.

\paragraph{Polynomial methods.}
The Fischer product realizes Gram permanents as polynomial inner products,
as in Prabha and Pattekar~\cite[Lemmas~2.1 and~2.2]{PP} on block permanents.
In his work on Chollet's conjecture, T.~Zhang~\cite[Lemma~2.2, (2.6)--(2.10)]{TZ}
uses the Gaussian form of this identity and differentiates a product with two
factors omitted to bound permutation marginals. We retain the full two-vector
Gram matrix and use the null equation to relate the mixed derivatives for
different deleted pairs.

\paragraph{Organization and computation.}
\Cref{sec:induction,sec:radial} establish the induction scheme and the passage
from singular matrices to all least eigenvalues. \Cref{sec:pair,sec:reverse,sec:row}
prove the singular step. The only computer-assisted parts are scalar estimates
in \Cref{app:curve,app:kernel,app:chord}. The proofs specify the polynomial
and rational tests on closed intervals, including a uniform treatment of all
$n\ge100$. \Cref{app:check} explains the certificates and the independent
interpolation check. All terminating decimals denote exact rational numbers.

\section{Induction and the reference curve}\label{sec:induction}

Write $\mathcal T_n$ for the assertion of \Cref{thm:main} in order $n$,
including the equality cases, and $\mathcal S_n$ for its specialization to
$t=1$. Two propositions implement \Cref{fig:induction}.

\begin{proposition}[Extension from the endpoint]\label{prop:radial}
For $n\ge3$, the assertions $\mathcal T_{n-1}$ and $\mathcal S_n$ imply
$\mathcal T_n$.
\end{proposition}

\begin{proposition}[Singular step]\label{prop:singular}
For $n\ge5$, the assertions $\mathcal T_{n-2}$ and $\mathcal T_{n-1}$ imply
$\mathcal S_n$.
\end{proposition}

\minimumtheorem*

\begin{proof}[Proof of \Cref{thm:main} using \Cref{prop:radial,prop:singular}]
For $n=2$, a correlation matrix with off-diagonal entry $a$ has least
eigenvalue $1-|a|$ and permanent $1+|a|^2$. A diagonal phase change makes
$a=-|a|$, proving $\mathcal T_2$. We prove $\mathcal S_3$ and $\mathcal S_4$
in \Cref{lem:base}. Applying \Cref{prop:radial} successively gives
$\mathcal T_3$ and $\mathcal T_4$. For each $n\ge5$, assume all lower orders.
\Cref{prop:singular} gives $\mathcal S_n$, after which \Cref{prop:radial}
gives $\mathcal T_n$. This proves the theorem by strong induction.
\end{proof}

\subsection{Products of linear forms}

We use the inner product conjugate-linear in the first variable. If
$A_{ij}=\ip{v_i}{v_j}$ with $v_i\in\C^d$, let $L_i$ denote both the linear
form $\sum_a v_{ia}z_a$ and multiplication by that form. On the space of
holomorphic polynomials use the inner product
$\ip{z^\alpha}{z^\gamma}=\mathbf 1_{\alpha=\gamma}\,\alpha!$, where
$\alpha!=\prod_a\alpha_a!$. The adjoint of $L_i$ is
$D_i=\sum_a\overline{v_{ia}}\partial_{z_a}$ on the successive homogeneous
spaces. In particular
\begin{equation}\label{eq:comm}
 [D_i,L_j]=A_{ij}I,\qquad
 \norm{L_i g}^2=A_{ii}\norm g^2+\norm{D_i g}^2 .
\end{equation}
For $S\subseteq[n]=\{1,\ldots,n\}$ write $f_S=\prod_{k\notin S}L_k$,
as a polynomial. We abbreviate $f_{\{i\}}, f_{\{i,j\}}$ to $f_i,f_{ij}$
and use $A_{-S}$ for the principal submatrix on $[n]\setminus S$.
Write $A_{\widehat S,\widehat T}$ for deletion of rows $S$ and columns $T$.

\begin{lemma}[Fischer product and the block inequality]\label{lem:fischer}
If $|S|=|T|$, then
$\ip{f_S}{f_T}=\per A_{\widehat S,\widehat T}$.
For any partition $[n]=S\sqcup T$,
\[
                \per A\ge \per A_{-S}\,\per A_{-T}.
\]
In particular, for $A\in\corr_n$ every principal permanent is at least one.
\end{lemma}
\begin{proof}
Moving one factor from the first slot to the second applies its adjoint
to the product there. By \eqref{eq:comm} this gives the row expansion of
the permanent. Iteration proves the first assertion, with empty product one.

For any polynomial $g$, multiplication $L_g$ satisfies
\[
 L_g^* L_g=\sum_{\alpha}\frac{1}{\alpha!}
                L_{\partial^\alpha g}L_{\partial^\alpha g}^* .
\]
Indeed, in $\overline g(\partial)(g h)$ group the terms of the product rule
by the multi-index $\alpha$ of derivatives hitting $g$. A monomial
$\overline{g_\gamma}\partial^\gamma$ contributes the factor
$\overline{g_\gamma}\binom{\gamma}{\alpha}\partial^{\gamma-\alpha}$ acting on
$h$, as on the right. For homogeneous $g$ of degree $k$, the terms
$|\alpha|=k$ sum to $\norm g^2 I$, and every other term is positive
semidefinite. Thus $\norm{gh}^2\ge\norm g^2\norm h^2$. Apply this to the
two complementary products. Iteration proves the final assertion.
\end{proof}

For a nonzero off-diagonal entry $A_{ij}$ the block on $i,j$ has permanent
$1+|A_{ij}|^2>1$. This also gives uniqueness of the unrestricted minimum.

\paragraph{A rank-two example.}
For a real planar configuration write $v_j=(\cos\theta_j,\sin\theta_j)$.
A unitary change of coordinates replaces each vector by
$(e^{\mathrm i\theta_j},e^{-\mathrm i\theta_j})/\sqrt2$. In the product of
the resulting forms, the coefficients of $z_1^n$ and $z_2^n$ both have
modulus $2^{-n/2}$. Their contributions alone give
$\per A\ge2n!/2^n$. For $\theta_j=\pi j/n$, the ratios
$e^{2\mathrm i\theta_j}$ run through all $n$th roots of unity. The product
is then proportional to $z_2^n-(-z_1)^n$, attaining the bound. This simple
argument depends on having only two coordinates. In the corank-one problem
the ambient dimension can grow with $n$.

\subsection{A tangent inequality between adjacent orders}\label{sec:tangent}

Let $\E$ mean integration against $e^{-x}\,dx$ on $[0,\infty)$.
For $a=t/(n-1)$ and $V=1+a-ax$ we have
\begin{equation}\label{eq:integral}
 P_n(t)=\sum_{j=0}^n \binom nj j!(-a)^j(1+a)^{n-j}
       =\E V^n.
\end{equation}
Indeed, choose $j$ rows from the rank-one part of $(1+a)I-aJ$.
The other rows fix their columns, leaving $j!$ terms. The expectation uses
$\E x^j=j!$. For $t>0$ the factor $V$ changes sign, so positivity of the
integrals below requires some care.

\begin{lemma}[Moment signs]\label{lem:moments}
For integers $k\ge1$, $r\ge0$ put $G_{k,r}(L)=\E x^{k-1}(L-x)^r$.
This is nonnegative for $L\ge k+r-1$, and positive there if $r\ne1$.
For $r\ge2$ it is nonnegative already for $L\ge k+r-2$.
\end{lemma}
\begin{proof}
The initial values are $(k-1)!$ and $(L-k)(k-1)!$. Integrating the
derivative of $x^k(L-x)^{r-1}e^{-x}$ gives, for $r\ge2$,
\[
 G_{k,r}=(L-k-r+1)G_{k,r-1}+(r-1)L G_{k,r-2}.
\]
Induction proves the first assertion. For the second, $r=2$ is immediate.
When $r\ge3$, set $z=k+r-2$. Two applications of the recurrence give
\[
 G_{k,r}(z)=z\big[(r-1)G_{k,r-2}(z)-(r-2)G_{k,r-3}(z)\big].
\]
Here $G_{k,r-2}(z)\ge G_{k,r-3}(z)\ge0$, by the initial values for $r=3$
and by the recurrence with leading coefficient one for $r\ge4$. On
$[z,\infty)$ the derivative $rG_{k,r-1}$ is nonnegative by the first assertion.
\end{proof}

\begin{lemma}[Shape of the curve]\label{lem:shape}
For $n\ge2$, $P_n'(0)=0$ and $P_n'(t)>0$ for $0<t\le1$.
The curve is strictly convex on $[0,1]$. For $n\ge6$ one also has
$P_n^{(4)}(t)\ge0$ on $[0,1]$.
\end{lemma}
\begin{proof}
Integration by parts using $(xe^{-x})'=(1-x)e^{-x}$ gives
\begin{equation}\label{eq:pprime}
 P_n'(t)=\frac n{n-1}\E(1-x)V^{n-1}
         =\frac{nt}{n-1}\E x V^{n-2}.
\end{equation}
For $t>0$, write $V=a(L-x)$ with $L=1+1/a\ge n$ and apply
\Cref{lem:moments} with $k=2,r=n-2$ (also $L>2$ when $r=1$).
For $j\in\{2,4\}$ and $n\ge j+2$, the sign of $P_n^{(j)}(t)$ is that of
$\E(1-x)^j V^{n-j}$. The part on $(0,1)$ is positive. For $t>0$, shifting
the remaining part by one gives
$e^{-1}a^{n-j} G_{j+1,n-j}(L-1)\ge0$ by the second bound in
\Cref{lem:moments}. At zero the sign is immediate. Finally
$P_2(t)=1+t^2$ and $P_3(t)=1+3t^2/4-t^3/4$ are strictly convex on $[0,1]$.
\end{proof}

\begin{lemma}[One deletion]\label{lem:tangent}
For $n\ge3$, $0\le t\le1$ and $0\le p\le 1/n$,
\begin{equation}\label{eq:tangent}
 P_{n-1}\left(t\frac{1-2p}{1-p}\right)
          \ge P_n(t)-tpP_n'(t)>0.
\end{equation}
The first inequality is an equality at $p=1/n$ and is strict for $t>0$
and $p<1/n$. In particular, $P_{n-1}(t)>P_n(t)$ for $t>0$.
\end{lemma}
\begin{proof}
Set $y=1/n$ and $s(p)=t(1-2p)/(1-p)$. At $\sigma=s(y)=(n-2)t/(n-1)$ the
linear factor in \eqref{eq:integral} is unchanged, so
\begin{equation}\label{eq:deleteone}
      P_{n-1}(\sigma)=\E V^{n-1}=P_n(t)-tyP_n'(t).
\end{equation}
This and \Cref{lem:fischer,lem:shape} imply the claimed positivity.
We show that
\begin{equation}\label{eq:slope}
 P_{n-1}'(\sigma)\ge (1-y)P_n'(t).
\end{equation}
For $t>0$ the difference, by \eqref{eq:pprime}, is
$ta\,\E x(x-1)V^{n-3}$. Put $r=n-3$, $M_j=\E x^j(L-x)^r$ with $L=1+1/a$.
Integrating the derivative of $x^2(L-x)^{r+1}e^{-x}$ yields
\[
 (L+r+3)(M_2-M_1)=(L-r-3)M_1+M_3\ge0
\]
by $L\ge r+3$ and \Cref{lem:moments}. This proves \eqref{eq:slope}, also
valid at $t=0$. Since $s(p)-\sigma=t(y-p)/[(1-p)(1-y)]$, the tangent at
$\sigma$ gives
\[
 P_{n-1}(s(p))\ge P_{n-1}(\sigma)+\frac{t(y-p)}{1-p}P_n'(t)
                \ge P_n(t)-tpP_n'(t).
\]
Strict convexity makes the first comparison strict if $t>0$ and $p<y$.
Taking $p=0$ proves the last assertion.
\end{proof}

\subsection{Initial singular orders}

\begin{lemma}\label{lem:base}
The assertions $\mathcal S_3$ and $\mathcal S_4$ hold.
\end{lemma}
\begin{proof}
For singular $A\in\corr_n$, put $S=\sum_{i<j}|A_{ij}|^2$.
The nonzero eigenvalues sum to $n$ and number at most $n-1$, so
\[
     n+2S=\tr A^2\ge n^2/(n-1),\qquad S\ge n/[2(n-1)] .
\]
Equality forces $A=\frac n{n-1}(I-uu^*)$ for a unit vector $u$.
The diagonal forces $|u_i|^2=1/n$ for every $i$. These are precisely the
desired matrices. For $n=3$ the identity $\per A-\det A=2S$ suffices.

For $n=4$ we use the decomposition of Schubr~\cite[Lemma~4.1]{Schubr}.
Set $B=A-I$ and $\delta=S-2/3$. Let $z_1,z_2,z_3$ be the products of
the two edge moduli in the three perfect matchings of $K_4$, and put
$D=\sum_i z_i^2$. Let $C$ be the sum of the real parts of the three
undirected four-cycle products, choosing either orientation for each.
The odd permutations are the transpositions and four-cycles. Therefore
\[
 \per A=2S+4C=2S+2D-2\det B,\qquad \det B=D-2C .
\]
Each four-cycle is the union of two matchings. Hence
$C\le\sum_{i<j}z_i z_j\le D$ and $D\ge-\det B$.

Write the eigenvalues of $B$ as $-1,1/3+\eta_1,1/3+\eta_2,1/3+\eta_3$.
Then $\sum\eta_i=0$, $\sum\eta_i^2=2\delta$ and
\[
 -\det B=1/27-\delta/3+\eta_1\eta_2\eta_3
            \ \ge\ 1/27-\delta/3-2(\delta/3)^{3/2}.
\]
Indeed, for $\delta>0$ the two constraint gradients are independent. At a
product extremum subtracting two Lagrange equations gives
$(\eta_i-\eta_j)(\eta_k+2\mu)=0$ for all distinct $i,j,k$, with a common
multiplier $\mu$. Two coordinates must coincide, giving the stated bound.

For $0<\delta\le1/6$ use $D\ge-\det B$. For $1/6\le\delta\le1$ use $D\ge0$.
The respective lower bounds for $\per A-40/27$ are
\[
  2\delta/3-8(\delta/3)^{3/2},\qquad
  4\delta/3-2/27-4(\delta/3)^{3/2}.
\]
Both are positive on their indicated ranges, since $\sqrt{\delta/3}<1/4$
in the first and $4/3-4/(3\sqrt3)>4/9$ in the second.
If $\delta\ge1$, averaging \Cref{lem:fischer} over the three matchings
gives $\per A\ge1+S/3\ge14/9>40/27$. As $P_4(1)=40/27$, only the
trace equality case remains.
\end{proof}

\section{Stationarity and extension from the endpoint}\label{sec:radial}

For $t>0$ every $A\in\corr_n$ with $\lo(A)=1-t$ can be written uniquely as
$A=I+t(B-I)$ with $B\in\corr_n$ singular. In fact
$B=(A-(1-t)I)/t$. We work with this parametrization for the extension
step and use it again at $t=1$. Set
\[
    P=P(t,B)=\per A,\qquad
    C_{ij}=\frac{\per A_{\widehat j,\widehat i}}{P}.
\]
The order of the deleted indices makes $C$ the normalized gradient for the
trace pairing, so $d\log P=\tr(C\,dA)$ and $(AC)_{ii}=1$. Both statements
follow by expanding in a row. The matrix $C$ is Hermitian.

\begin{lemma}[Stationarity at fixed radius]\label{lem:stationary}
Let $n\ge3$ and assume $\mathcal T_{n-1}$. Fix $0<t\le1$ and minimize $P(t,B)$
over singular $B\in\corr_n$. At every minimizer, each $B_{-i}$ is positive
definite and $\ker B$ is spanned by a unit vector $u$ with no zero entries.
Writing $p_i=|u_i|^2$ and $\beta=\partial_t\log P(t,B)$ with $B$ fixed, we have
\begin{equation}\label{eq:station}
 C=\operatorname{diag}\bigl(1+(1-t)\beta p_i\bigr)-\beta uu^*,
 \qquad
 C_{ii}=\frac{\per A_{-i}}P=1-t\beta p_i,\qquad \beta\ge0.
\end{equation}
For $p=p_i=\min_jp_j$,
\begin{equation}\label{eq:one}
 (1-t\beta p)P\ \ge\
 P_{n-1}\left(t\frac{1-2p}{1-p}\right)
      \ \ge\ P_n(t)-tpP_n'(t).
\end{equation}
\end{lemma}
\begin{proof}
The feasible set is compact since its entries are bounded by one. Taking
$B=Y_n(1)$ shows $P\le P_n(t)$. If $B_{-i}$ were singular, the matrix
$A_{-i}$ would have least eigenvalue $1-t$. Then
$\per A\ge\per A_{-i}\ge P_{n-1}(t)>P_n(t)$ by
\Cref{lem:fischer,lem:tangent} and the induction hypothesis. This proves the
rank and support statements as well, since a null vector with a zero entry
would give a singular deletion.

On the real affine space of Hermitian matrices with unit diagonal, the
constraint near $B$ is just $\det B=0$. The other $n-1$ eigenvalues stay
positive. The determinant gradient is a positive multiple of $uu^*$ and has
nonzero projection onto the zero-diagonal subspace. Since $t>0$, the
Lagrange multiplier rule and orthogonality for the trace pairing give
$C=D-\gamma uu^*$ for a real diagonal $D$ and $\gamma\in\R$.
Taking the trace against $B-I$ shows that
$\partial_t\log P=\tr(C(B-I))=\gamma$, since $Bu=0$.
Using $(AC)_{ii}=1$ and $Au=(1-t)u$ now gives \eqref{eq:station}.
The sign of $\beta$ follows from $\per A\ge\per A_{-i}$.

For a minimizing coordinate, the vector $u_{-i}$ has squared norm $1-p$
and $u_{-i}^*B_{-i}u_{-i}=p$, by $Bu=0$ and $B_{ii}=1$. Thus
\[
    1-\lo(A_{-i})=t(1-\lo(B_{-i}))\ge t\frac{1-2p}{1-p}.
\]
Apply $\mathcal T_{n-1}$, monotonicity, and \Cref{lem:tangent}.
\end{proof}

\begin{proof}[Proof of \Cref{prop:radial}]
Minimize $R(t,B)=P(t,B)/P_n(t)$ on the product of the singular set with
$[0,1]$. The minimum is at most one. At $t=0$ the ratio is one, and at
$t=1$ it is at least one by $\mathcal S_n$. At any interior minimum,
\[
 \beta=\partial_t\log P(t,B)=P_n'(t)/P_n(t).
\]
By \eqref{eq:one} the ratio times $P_n(t)-tpP_n'(t)$ is at least this
same positive quantity. Hence the minimum is one.

Every interior equality case is now an interior minimum. Strictness in
\Cref{lem:tangent} implies $\min_i p_i=1/n$, so all the $p_i$ equal $1/n$.
For every $i$, equality in \eqref{eq:one} and strict increase of $P_{n-1}$
force the Rayleigh quotient to be minimal. Thus
$B_{-i}u_{-i}=u_{-i}/(n-1)$, and $Bu=0$ gives
$B_{ji}=-u_j/((n-1)u_i)$ for $j\ne i$. It follows that $B=U Y_n(1)U^*$
with $U_{ii}=\sqrt n\,u_i$, as required. The endpoints follow from
$A=I$ at zero and the assumed equality statement at one.
\end{proof}

\paragraph{The boundary information.}
For the rest of the main proof let $n\ge5$, assume $\mathcal T_{n-2}$ and
$\mathcal T_{n-1}$, and let $A$ minimize the permanent among singular
matrices in $\corr_n$. We use \Cref{lem:stationary} with $B=A$, $t=1$.
Conjugate by a diagonal unitary to make $u_i=\sqrt{p_i}>0$. We have
\begin{equation}\label{eq:boundary}
       C=I-\beta uu^*,\qquad
       P\le P_n(1)<2,\qquad 0\le\beta\le\beta_n:=P_n'(1)/P_n(1).
\end{equation}
For the upper bound on $\beta$, replace $P$ in the left side of
\eqref{eq:one} by $P_n(1)$, using $1-\beta p>0$ and $p>0$. This step
requires no radial extremality at the endpoint.

\section{Two deletions at a singular minimizer}\label{sec:pair}

We next derive two restrictions on every off-diagonal entry. The first
controls a row of mixed derivatives and will be used in \Cref{sec:reverse}.
The second is \eqref{eq:preview}, which we keep for \Cref{sec:row}.
Both follow from a single $2\times2$ Gram matrix.

Define the dimensionless parameters
\begin{equation}\label{eq:parameters}
 y=1/n,\quad m=n\min_i p_i,\quad M=n\max_i p_i,\quad
 \alpha=n(2\beta-1),\quad B_n=n(2\beta_n-1).
\end{equation}
In particular $0<m\le1\le M$. We use the following facts about the model
curve. Their proof, including the uniform estimates in the order $n$, is
in \Cref{app:curve}.

\begin{lemma}[Reference values]\label{lem:reference}
For $n\ge5$, let
\[
   t_i=1-\frac{i}{n-1},\qquad F_i(z)=\frac{P_{n-i}(z)}{P_n(1)}
       \qquad(i=1,2).
\]
Then $0<B_n<1$, $\beta_n<3/5$ and
\begin{equation}\label{eq:values}
\begin{aligned}
 F_1(t_1)&=1-y\beta_n, & F_1'(t_1)&=\frac{(1-y)^2(1-\beta_n)}{1-2y},\\
 F_2(t_2)&=1-y, & F_2'(t_2)&=\frac{(1-y)^2[\beta_n-(1+\beta_n)y]}{1-3y}.
\end{aligned}
\end{equation}
For $n\ge9$ put $\tau=\max\{0.229,\,0.25-0.42y\}$. We have
\begin{equation}\label{eq:B}
     0.35<\frac{B_n-1/2}{y}<0.41
\end{equation}
and the two estimates
\begin{align}
 F_1(z)&\ge F_1(t_1)+F_1'(t_1)(z-t_1)+0.235(z-t_1)^2
     &&(t_1\le z\le1),\label{eq:quad1}\\
 F_2(z)&\ge F_2(t_2)+F_2'(t_2)(z-t_2)+\tau(z-t_2)^2
     &&\left(1-\frac4{n-4}\le z\le1\right).\label{eq:quad2}
\end{align}
\end{lemma}

\subsection{The derivative Gram matrix}

Use the forms from \Cref{sec:induction} for $A$, scaling the inner product
in \emph{every} degree by the same factor $1/P$. Thus
\[
       \inn gh=\ip gh/P,\qquad \nn g^2=\inn gg .
\]
In this notation $\nn{f_\varnothing}^2=1$ and
\begin{equation}\label{eq:normalized}
 \inn{f_i}{f_j}=C_{ji}=\mathbf 1_{i=j}-\beta u_i u_j,\qquad
              \sum_j u_jD_j=0 .
\end{equation}
The first identity uses the transpose of the gradient in
\Cref{lem:stationary}. The second follows from $\sum_j u_jv_j=0$ and the
reality of $u_j$.

Fix distinct $i,j$ and, for this pair, abbreviate
\[
 \begin{gathered}
  p=p_i,\quad q=p_j,\quad r=\sqrt{pq},\quad S=p+q,\quad
  a=A_{ij},\quad b=-\operatorname{Re} a,\\
  s=\nn{f_{ij}}^2=\per A_{-ij}/P,\qquad x=1-s,\\
  X_{ij}=D_i f_{ij},\qquad Z_{ij}=D_iD_j f_{ij},\qquad
  d_{ij}=\nn{Z_{ij}}^2.
 \end{gathered}
\]
By \Cref{lem:fischer} and \eqref{eq:boundary}, $1\ge s\ge1/P>1/2$.
In particular $0\le x<1/2$.

\begin{lemma}[Pair inequalities]\label{lem:pair}
For every such pair,
\begin{align}
 x&\ge\beta\max\{p,q\},\qquad s\ge1-\beta S,\label{eq:rangeS}\\
 2\beta r b-s|a|^2 &\ge \frac{\beta p}{1-2\beta p}\,d_{ij},\label{eq:resid}\\
 (S+2rb)s &\le S-\beta(p-q)^2.\label{eq:cross}
\end{align}
Moreover $\beta>0$ and $0\le b\le |a|\le 2\beta r/(1-\beta S)$.
\end{lemma}
\begin{proof}
Since $f_i=L_j f_{ij}$ and $f_j=L_i f_{ij}$, \eqref{eq:comm} gives
\begin{equation}\label{eq:gram}
 \operatorname{Gram}_0(X_{ij},X_{ji})=
 \begin{pmatrix}
    x-\beta q & -\beta r-\overline a\,s\\
    -\beta r-a s & x-\beta p
 \end{pmatrix}.
\end{equation}
In particular the first diagonal entry uses $q$. For the upper right
entry, move $L_j$ to the second slot and use
$D_j L_i=L_iD_j+\overline a I$ to obtain
$\inn{f_i}{f_j}=\inn{X_{ij}}{X_{ji}}+\overline a\,s$.

Write $g_i=D_i f_i$. From $L_i f_i=f_\varnothing$ we get
$\nn{g_i}^2=1-\nn{f_i}^2=\beta p$. Expand
$g_i=a f_{ij}+L_j X_{ij}$. The mixed inner product
$\inn{f_{ij}}{L_j X_{ij}}=\inn{X_{ji}}{X_{ij}}=-\beta r-a s$
occurs with scalar $\overline a$. Thus
\[
 \beta p=|a|^2s+x-\beta q+d_{ij}
           +2\operatorname{Re}\big[\overline a(-\beta r-a s)\big].
\]
Setting $\delta=\beta S-x$ yields
\begin{equation}\label{eq:mixed}
    d_{ij}=\delta+s|a|^2-2\beta r b .
\end{equation}
Taking the determinant of \eqref{eq:gram} and substituting \eqref{eq:mixed}
gives
\[
  0\le (x-\beta p)(x-\beta q)-|\beta r+\overline a\,s|^2
                     =(1-2x)\delta-s d_{ij}.
\]
Since $1-2x>0$, we have $\delta\ge0$. Together with the diagonal entries
this proves \eqref{eq:rangeS}. Also
\[
   2\beta r b-s|a|^2=\delta-d_{ij}
     \ge\frac{x}{1-2x}\,d_{ij}
     \ge\frac{\beta p}{1-2\beta p}\,d_{ij}.
\]
If $\beta=0$, all off-diagonal entries vanish by this inequality, contradicting
singularity. It also gives $b\ge0$ and the claimed upper bound for $|a|$,
since $1-\beta S>0$.

Finally evaluate the quadratic form in \eqref{eq:gram} at $(u_j,-u_i)$.
This gives the identity
\[
  \nn{u_jX_{ij}-u_iX_{ji}}^2
       = S-\beta(p-q)^2-(S+2rb)s,
\]
which proves \eqref{eq:cross}.
\end{proof}

\subsection{Estimates in the row of a largest coordinate}

Choose $i$ with $p=p_i=My$, and let $j$ vary over the other indices.
The real part of the $i$th null equation gives $\sum_{j\ne i}rb=p$,
where $r,b,q$ always refer to the pair $i,j$.
Put $w=2\beta p=(1+\alpha y)My$ and $R_k=\sum_{j\ne k}|A_{kj}|^2$.

\begin{lemma}[Row and spectral bounds]\label{lem:row}
We have $0\le\alpha\le B_n<1$, $w<1$, and
\begin{equation}\label{eq:spread}
 \frac{\alpha}{m}\ge \frac{M-1}{2-y(M+m)} .
\end{equation}
The row, the mixed derivatives and the spectral norm satisfy
\begin{align}
 \frac{p}{1-p}\le R_i&\le \frac{w}{1-w},&
 \sum_{j\ne i}d_{ij}&\le\frac{(2\beta-1)(1-w)}{\beta(1-p)},\label{eq:upper}\\
 \norm A_{\op}&\le\Omega:=
      \frac{1}{1-y}+\sqrt{\frac{2\beta}{1-w}-\frac1{1-y}} .\label{eq:omega}
\end{align}
\end{lemma}
\begin{proof}
We have $w<1$ directly from $\beta p\le x<1/2$ for any $j\ne i$.
The bound for $|a|$ in \Cref{lem:pair} gives
\[
 1\le 2\beta\sum_{j\ne i}\frac{q}{1-\beta(p+q)}
       \le\frac{2\beta(1-p)}{1-2\beta p}.
\]
Hence $2\beta\ge1$, and \eqref{eq:boundary} gives $\alpha\le B_n$.
Multiply the first inequality by $1-2\beta p$ and retain the difference
between $p$ and $q$. This gives
\[
  2\beta-1\ \ge\
     2\beta^2\sum_{j\ne i}\frac{q(p-q)}{1-\beta(p+q)}
       \ \ge\ \frac{2\beta^2 m y (M-1)}{1-\beta y(M+m)},
\]
where $q\ge my$ and $\sum_{j\ne i}(p-q)=M-1$.
Divide by $my$ and use $\beta\ge1/2$ to get \eqref{eq:spread}.

Cauchy--Schwarz in the null equation gives $p\le(1-p)R_i$.
On the other hand, summing \eqref{eq:resid} and using $s\ge1-w$ gives
\[
 (1-w)R_i+\frac{\beta p}{1-w}\sum_{j\ne i}d_{ij}
                      \le 2\beta p .
\]
This proves the upper bound on $R_i$. Substitution of its lower bound leaves
at most $p(2\beta-1)/(1-p)$ for the second term, proving \eqref{eq:upper}.

For any row $k$, the same argument using the global bound $s\ge1-w$
gives $R_k\le2\beta p_k/(1-w)$. The $n-1$ positive eigenvalues $\lambda_j$
of $A$ have sum $n$ and sum of squares $n+\sum_k R_k$. Consequently
\[
    \sum_{j=1}^{n-1}\left(\lambda_j-\frac n{n-1}\right)^2
       =\sum_k R_k-\frac n{n-1}
       \le \frac{2\beta}{1-w}-\frac1{1-y}.
\]
This implies \eqref{eq:omega}.
\end{proof}

\section{A lower bound from mixed derivatives}\label{sec:reverse}

The numerator $M-1$ in \eqref{eq:spread} makes that bound weak when the
largest coordinate is close to the mean. We now obtain a separate restriction
on $\alpha$. The key is to estimate the same mixed derivatives as in
\eqref{eq:upper} by projecting a linear combination onto one vector.
Throughout this section $p=My$ and $i$ is the chosen largest coordinate.

\Needspace{6\baselineskip}
\begin{lemma}[A second necessary inequality]\label{lem:reverse}
With the notation of \Cref{lem:row},
\begin{equation}\label{eq:reverse}
  1-\frac{\alpha}{M(1+\alpha y)}-\frac{w}{1-w}
   \ \le\ \frac{\sqrt{\beta(1-p)w}}{1-w}
     +\sqrt{\frac{(1-3y)\alpha\Omega}{\beta(1-p)}} .
\end{equation}
\end{lemma}
\begin{proof}
Recall $g_i=D_i f_i$ and define $H_i=D_i g_i$, $\ell=\nn{H_i}^2$.
First we compute
\begin{equation}\label{eq:H}
 \ell=R_i-2\beta p\le\frac{w^2}{1-w},\qquad
 \inn{X_{ij}}{H_i}=A_{ij}+2\beta u_i u_j.
\end{equation}
Indeed, the product rule gives $g_i=\sum_{k\ne i} A_{ik} f_{ik}$ and
$L_i g_i=\sum_{k\ne i} A_{ik} f_k$. By \eqref{eq:comm} the squared norm of
$L_i g_i$ in the scaled inner product is $\beta p+\ell$. By
\eqref{eq:normalized} it is $R_i-\beta|\sum_{k\ne i}A_{ik}u_k|^2=R_i-\beta p$.
This and \eqref{eq:upper} give the first assertion. For the second, the
polarized form of \eqref{eq:comm} gives
\begin{align*}
 \inn{X_{ij}}{H_i}
 &=\inn{L_i f_{ij}}{L_i g_i}-\inn{f_{ij}}{g_i}\\
 &=\sum_{k\ne i}A_{ik}\inn{f_j}{f_k}-\inn{L_i f_{ij}}{f_i}\\
 &= A_{ij}+\beta u_i u_j+\beta u_i u_j .
\end{align*}

For $j\ne i$, differentiate $g_i=A_{ij} f_{ij}+L_j X_{ij}$ to obtain
$D_j g_i=X_{ij}+A_{ij} X_{ji}+L_j Z_{ij}$. Applying the null relation
$\sum_j u_j D_j=0$ to $g_i$ gives
\begin{equation}\label{eq:T}
 T_i:=\sum_{j\ne i}u_j L_j Z_{ij}
   =-u_i H_i-\sum_{j\ne i}u_j X_{ij}
                 -\sum_{j\ne i}u_j A_{ij} X_{ji}.
\end{equation}
The first two terms can be estimated jointly. By \eqref{eq:H},
\[
  \inn{\sum_{j\ne i}u_j X_{ij}}{H_i}
    =-\sqrt p\,\kappa,\qquad
   \kappa=1-2\beta(1-p)=w-\alpha y>0 .
\]
Here $w\ge y$ and $\alpha<1$. In particular $\ell>0$.
By \eqref{eq:gram} and \eqref{eq:rangeS},
$\nn{X_{ji}}^2=x-\beta p\le\beta q$. The last sum in
\eqref{eq:T} has norm at most
$\sqrt{\beta}\sum_{j\ne i}q|A_{ij}|\le\sqrt{\beta p(1-p)R_i}$,
using $\sum_{j\ne i}q^2\le p(1-p)$.
Taking the real projection of \eqref{eq:T} onto $H_i/\sqrt\ell$ now yields
\begin{equation}\label{eq:lowerT}
      \nn{T_i}\ \ge\ \sqrt p\,\frac{\kappa-\ell}{\sqrt\ell}
                        -\sqrt{\beta p(1-p)R_i}.
\end{equation}

For the upper bound, let $\mathcal H_k$ denote the homogeneous space of
degree $k$, with the scaled norm. The map
\[
    \mathcal L:\bigoplus_{j\ne i}\mathcal H_{n-4}\longrightarrow\mathcal H_{n-3},
       \qquad (h_j)_{j\ne i}\longmapsto\sum_{j\ne i}u_j L_j h_j
\]
satisfies $\mathcal L\mathcal L^*=\sum_{j\ne i}p_j L_jD_j$.
In a unitary coordinate system diagonalizing
$K=\sum_{j\ne i}p_j v_jv_j^*$, this operator is
$\sum_a\lambda_a(K)z_a\partial_{z_a}$. Such a change of coordinates preserves
the inner product by the Gram formula on products of linear forms, which
span each homogeneous space. The eigenvalue on $z^\gamma$ is
$\sum_a\gamma_a\lambda_a(K)\le(n-3)\norm K_{\op}$.
As $K\preceq p\sum_j v_jv_j^*$ and $\sum_j v_jv_j^*$ has the same nonzero
spectrum as $A$, it follows that
\[
     \nn{T_i}^2\le(n-3)p\Omega\sum_{j\ne i} d_{ij}.
\]
The factor $n-3$ comes from the degree after multiplication by $L_j$.

Combine this upper bound with \eqref{eq:upper} and \eqref{eq:lowerT} and divide by
$\sqrt{p(1-w)}>0$. The function $(\kappa-\ell)/\sqrt\ell$ decreases in
$\ell>0$, so we can substitute $\ell=w^2/(1-w)$ in the lower bound.
After this substitution the first term becomes
$\kappa/w-w/(1-w)$, with $\kappa/w=1-\alpha/[M(1+\alpha y)]$.
Using $R_i\le w/(1-w)$ and $(n-3)(2\beta-1)=(1-3y)\alpha$ gives
\eqref{eq:reverse}. No sign assumption on the left side was used.
\end{proof}

\subsection{The resulting coordinate range}

Here is the scalar consequence of the preceding estimates. A lower bound
depending on $M$ lets us use one comparison for all $n\ge9$. Define $h$
and $K_n$ for the indicated ranges by
\begin{equation}\label{eq:h}
\begin{aligned}
    K_5&=3/2,\qquad K_6=K_7=K_8=7/4,\qquad K_n=2\quad(n\ge9),\\
    h&=18/25 \quad(5\le n\le8),\\
    h&=0.74-0.075l+0.205l^2-y(0.18+0.02l+1.46l^2)
                 \quad(n\ge9),\qquad l=M-1 .
\end{aligned}
\end{equation}

\begin{lemma}[Localization]\label{lem:local}
For $n\ge5$, suppose $0<m\le1\le M$, $M+(n-1)m\le n$,
$0\le\alpha\le B_n$, and put $\beta=(1+\alpha y)/2$,
$p=My$, $w=2\beta p<1$, where $\Omega$ is given by \eqref{eq:omega}.
Suppose \eqref{eq:spread} and \eqref{eq:reverse} hold together with
\begin{equation}\label{eq:localinput}
             1-\beta my\ \ge\ F_1\left(\frac{1-2my}{1-my}\right).
\end{equation}
Then
\[
        1\le M<K_n,\qquad 0.67<h<0.88,\qquad h<m\le1 .
\]
\end{lemma}

We prove \Cref{lem:local} in \Cref{app:kernel}. The role of
\eqref{eq:localinput} is to bound $\alpha$ from above as a function of the
smallest coordinate. Small $m$ makes this upper bound incompatible with
either \eqref{eq:spread} or \eqref{eq:reverse}. All the hypotheses hold at
our minimizer. The sum condition follows from $\sum_i p_i=1$ and
\eqref{eq:localinput} from \eqref{eq:one} with $P\le P_n(1)$.

\section{Summing the two-deletion inequalities}\label{sec:row}

We finish the singular step using the full spectral statement in order $n-2$.
Keep $i$ fixed with $p=p_i=My$ and let $Q=nq=np_j$ for $j\ne i$.
By \Cref{lem:local}, $h\le Q\le M\le K_n$. Define
\begin{equation}\label{eq:z}
 S=y(M+Q),\qquad c=2\sqrt{pq}\,b,\qquad
 z(c)=1-\frac{S-c}{1-S}.
\end{equation}
We have $S<1$ and $0\le c\le S$, using \Cref{lem:pair} and $|A_{ij}|\le1$.
The truncated null vector on the remaining indices has squared norm $1-S$.
Its quadratic form under $A_{-ij}$ is
$\norm{u_i v_i+u_jv_j}^2=S-c$. It follows from $\mathcal T_{n-2}$ and
\eqref{eq:boundary} that
\begin{equation}\label{eq:twoind}
 s=\frac{\per A_{-ij}}{P}
   \ \ge\ F_2(1-\lo(A_{-ij}))
   \ \ge\ F_2(\max\{0,z(c)\}).
\end{equation}

\subsection{A tangent bound for each pair}

On the range of $z(c)$ define
\begin{equation}\label{eq:f}
 f(z)=
 \begin{cases}
   F_2(\max\{0,z\}),&5\le n\le8,\\
   1-y+d(z-t_2)+\tau(z-t_2)^2,\quad d=F_2'(t_2),&n\ge9.
 \end{cases}
\end{equation}
For $n\ge9$ we have $S\le4y$, so
$z(c)\ge1-4/(n-4)\ge1/5$ even at $c=0$. Thus \Cref{lem:reference} gives
$s\ge f(z(c))$ in both ranges.

On this interval $f$ is positive, nondecreasing and convex. In the small
orders use \Cref{lem:shape} and $F_2'(0)=0$. For $n\ge9$, write
\[
 d=\frac{(1-y)^2}{2}
       \left(1+\frac{y(1-y)B_n}{1-3y}\right).
\]
By \eqref{eq:B}, $(1-y)^2/2\le d<0.55$. Also
$z-t_2\ge 2y/(1-y)-4y/(1-4y)\ge-0.55$,
since the latter difference decreases on $[0,1/9]$.
These bounds and $\tau\le1/4$ give $f>0$ and $f'>0$.

For fixed $M,Q$, put
\[
   \psi(c)=(S+c) f(z(c)),\qquad c_*=\frac{2y^2 M Q}{1-y}.
\]
This function is strictly increasing and convex on $[0,S]$, as the product
of positive nondecreasing convex functions with strictly increasing first
factor. Moreover $0<c_*<S$ since $c_*/S\le\max\{p,q\}/(1-y)<1$.
By \eqref{eq:cross}, \eqref{eq:twoind} and $\beta\ge1/2$,
\[
           \psi(c)\le S-\tfrac12 y^2(M-Q)^2 .
\]
Taking the tangent to $\psi$ at $c_*$ and using $\psi'(c_*)>0$ gives
\begin{equation}\label{eq:Hdef}
  c\le c_*+y^3 H(M,Q),\qquad
  H(M,Q)=\frac{S-\tfrac12y^2(M-Q)^2-\psi(c_*)}{y^3\psi'(c_*)}.
\end{equation}
The scale $y^3$ extracts the first possible correction. The cancellations
that justify this choice also keep the coefficient tests bounded in degree
as $y$ tends to zero. When $M=Q=1$, we have $z(c_*)=t_2$ and
$\psi(c_*)=(S+c_*)(1-y)=S$. Hence
\begin{equation}\label{eq:zeroH}
                          H(1,1)=0 .
\end{equation}

\subsection{From a chord to a strict row bound}

The two inequalities needed to sum \eqref{eq:Hdef} are scalar. We state
them on a full interval so they can be checked independently of the
existence of a minimizer.

\begin{lemma}[Upper chord and endpoint comparison]\label{lem:chord}
For $n\ge5$, $1\le M\le K_n$ and $h\le Q\le M$, with $h$ as in
\eqref{eq:h}, we have
\begin{equation}\label{eq:chord}
 H(M,Q)\le \frac{Q-h}{M-h}H(M,M)+\frac{M-Q}{M-h}H(M,h).
\end{equation}
If $M>1$, then
\begin{equation}\label{eq:gap}
 \big[1-h-y(M-h)\big]\frac{H(M,M)}{M-1}+H(M,h)
                    <\frac{2M(M-h)}{1-y}.
\end{equation}
\end{lemma}

The proof in \Cref{app:chord} uses convexity in $Q$ for $n\ge9$ and
checks the chord directly in the four smaller orders. We now use the lemma
to prove the strict inequality required in the overview.

\begin{proof}[Proof of \Cref{prop:singular}]
First suppose $M>1$. For the chosen row,
\[
 \sum_{j\ne i} c=2p,\qquad
 \sum_{j\ne i} c_*=\frac{2p(1-p)}{1-y},\qquad
 \sum_{j\ne i} Q=n-M .
\]
Thus \eqref{eq:Hdef} implies
\begin{equation}\label{eq:shortfall}
       y\sum_{j\ne i} H(M,Q)\ge \frac{2M(M-1)}{1-y}.
\end{equation}
On the other hand, summing the chord \eqref{eq:chord} and then applying
\eqref{eq:gap} gives
\[
 y\sum_{j\ne i}H(M,Q)
 \le \left(\frac{1-h}{M-h}-y\right)H(M,M)
          +\frac{M-1}{M-h}H(M,h)
 < \frac{2M(M-1)}{1-y} .
\]
This contradicts \eqref{eq:shortfall}.

It remains to identify the matrix when $M=1$. All $p_i$ equal $y$, so
every row can play the role of the chosen row. By \eqref{eq:zeroH} we have
$c\le c_*$ for each pair. The two row sums agree, forcing $c=c_*$ for
all pairs. To determine the imaginary parts, return to the full inequality
\eqref{eq:twoind}. Here $z(c_*)=t_2>0$, and \eqref{eq:cross} gives
\[
       1-y=\frac{S}{S+c_*}\ \ge\ s
         \ \ge\ F_2(1-\lo(A_{-ij}))\ \ge\ F_2(t_2)=1-y .
\]
Strict increase of $F_2$ forces equality in the two-deletion Rayleigh
quotient. The all-ones vector on the remaining indices is therefore an
eigenvector of $A_{-ij}$ with eigenvalue $1-t_2=2/(n-1)$. Since
$A\one=0$, for any three distinct indices we get the \emph{complex} equality
\[
                    A_{ki}+A_{kj}=-\frac{2}{n-1}.
\]
For fixed $k$ there are at least three other indices. Comparing two pairs
sharing one of them shows that all off-diagonal entries in row $k$ coincide.
Each equals $-1/(n-1)$.

Undoing the phase normalization gives exactly the orbit of $Y_n(1)$.
Since this orbit is feasible and we considered an arbitrary minimizer, this
proves $\mathcal S_n$ and completes the induction.
\end{proof}

\section{Concluding remarks}\label{sec:conclusion}

\paragraph{A sharp bound independent of dimension.}
For fixed $0<t\le1$, we have
\[
      P_n(t)\ \downarrow\ \frac{e^t}{1+t}\qquad(n\longrightarrow\infty).
\]
Strict decrease follows from \Cref{lem:tangent}. To evaluate the limit,
use \eqref{eq:integral}. On the region $V\ge0$, extend $V^n$ by zero
outside this region. The resulting function is bounded by
$(1+t/(n-1))^n\le e^2$ and converges pointwise to $e^{t(1-x)}$.
The integral of $|V|^n$ over $V<0$ is at most $n!/(n-1)^n$, which tends
to zero since the ratio of successive bounds is $(1+1/n)(1-1/n)^n\le
3/(2e)$. Dominated convergence gives the limit. By \Cref{thm:main} the
infimum over all orders at least two with $\lo(A)\le1-t$ is therefore
$e^t/(1+t)$. No finite order attains it. At $t=0$ the infimum is one,
attained at the identity in every order.

\paragraph{Further directions.}
The spectral extension explains why a bound on the singular boundary is
useful even for positive definite matrices. In particular,
\Cref{prop:radial} alone transfers the singular result through any finite
order to the entire parameter interval through that order. The proof of
\Cref{prop:singular} in turn uses the extension twice, at two different
orders.

One remaining question is quantitative. For fixed $n$ and $t>0$, how does
the excess $\per A-P_n(t)$ control the squared Frobenius distance to the
minimizing orbit? Compactness gives a positive gap away from each neighborhood
of the orbit. It gives no rate as the neighborhood shrinks.
\Cref{app:projection} gives a sharp estimate for a specific weighted measure
of nonuniformity on the normalized projections. A bound for general matrices
would also have to control changes in the nonzero spectrum. A second question
is whether the two-deletion comparison can be proved directly without the
scalar certificates.

\Needspace{9\baselineskip}
\section*{Computation and AI assistance}

The exact scalar checks are part of the proof. The accompanying code
regenerates them from the formulas in the appendices. AI assistance was
used in developing the proof, checking derivations, preparing the code,
examining references and drafting this manuscript. The additional tests of
individual matrices and the local Lean checks have the limited scope
described in \Cref{app:check}. This preprint has not undergone journal
peer review or end-to-end formal verification.

\Needspace{9\baselineskip}
\pdfbookmark[1]{References}{bib}
\bibliographystyle{alpha}
\bibliography{refs}

@article{Djo,
  author = {D. {\v Z}. Djokovi{\'c}},
  title = {Simple proof of a theorem on permanents},
  journal = {Glasgow Mathematical Journal},
  volume = {10},
  number = {1},
  pages = {52--54},
  year = {1969},
  doi = {10.1017/S0017089500000525},
  note = {\doiurl{10.1017/S0017089500000525}}
}

@article{FF,
  author = {C. L. Frenzen and I. Fischer},
  title = {On a conjecture of {Pierce} for permanents of singular correlation matrices},
  journal = {SIAM Journal on Matrix Analysis and Applications},
  volume = {14},
  number = {1},
  pages = {74--81},
  year = {1993},
  doi = {10.1137/0614006},
  note = {\doiurl{10.1137/0614006}}
}

@article{GP,
  author = {Robert Grone and Stephen Pierce},
  title = {Permanental inequalities for correlation matrices},
  journal = {SIAM Journal on Matrix Analysis and Applications},
  volume = {9},
  number = {2},
  pages = {194--201},
  year = {1988},
  doi = {10.1137/0609016},
  note = {\doiurl{10.1137/0609016}}
}

@article{Lieb,
  author = {Elliott H. Lieb},
  title = {Proofs of some conjectures on permanents},
  journal = {Journal of Mathematics and Mechanics},
  volume = {16},
  number = {2},
  pages = {127--134},
  year = {1966},
  note = {\href{https://iumj.s3-us-west-2.amazonaws.com/abstracts/16008_abs.pdf}{First page}}
}

@article{Pate,
  author = {Thomas H. Pate},
  title = {The best lower bound for the permanent of a correlation matrix of rank two},
  journal = {Linear and Multilinear Algebra},
  volume = {51},
  number = {3},
  pages = {263--278},
  year = {2003},
  doi = {10.1080/0308108031000081304},
  note = {\doiurl{10.1080/0308108031000081304}}
}

@misc{PP,
  author = {Adithya Prabha and Yash Pattekar},
  title = {A sharp cut inequality and four-block bounds for {Marcus}'s block-permanent conjecture with {$2\times 2$} blocks},
  year = {2026},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2612.27459v1}{arXiv:2612.27459v1}}
}

@misc{Schubr,
  author = {Scott Schubr},
  title = {{Pierce}'s conjecture on permanents of singular correlation matrices in orders three to eight},
  howpublished = {Preprint, Luminary Research Archive,
    \href{https://research.luminaryoddities.org/LO-2026-0578/v/10}{LO-2026-0578}, edition 10},
  month = {December 25},
  year = {2026},
  doi = {10.5281/zenodo.25640371},
  note = {\doiurl{10.5281/zenodo.25640371}}
}

@article{TG,
  author = {J. Titi and J. Garloff},
  title = {Fast determination of the tensorial and simplicial {Bernstein} forms of multivariate polynomials and rational functions},
  year = {2017},
  journal = {Reliable Computing},
  volume = {25},
  pages = {24--37},
  note = {\href{https://www.reliable-computing.org/reliable-computing-25-pp-024-037.pdf}{Article}}
}

@misc{FZ,
  author = {Fuzhen Zhang},
  title = {An update on a few permanent conjectures},
  year = {2016},
  howpublished = {\href{https://arxiv.org/abs/1608.02844v1}{arXiv:1608.02844v1}}
}

@misc{TZ,
  author = {Teng Zhang},
  title = {A solution to {Chollet}'s permanent conjecture},
  year = {2026},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2612.07595v1}{arXiv:2612.07595v1}}
}

@misc{Wanless,
  author = {Ian M. Wanless},
  title = {{Lieb}'s permanental dominance conjecture},
  year = {2022},
  howpublished = {\href{https://arxiv.org/abs/2202.01867v1}{arXiv:2202.01867v1}}
}

@misc{WP,
  author = {Peiwei Wu and Qian Peng},
  title = {Explicit finite-order reduction of {Lieb}'s permanental dominance conjecture for all alternating-group characters},
  howpublished = {Preprint, Zenodo, version 2.0.0},
  year = {2026},
  doi = {10.5281/zenodo.25075758},
  note = {\doiurl{10.5281/zenodo.25075758}}
}

\clearpage
\appendix

\section{Estimates for the reference curve}\label[appendix]{app:curve}

We prove \Cref{lem:reference}. The only dependence on unbounded orders in
the computation will be through a moment bounded uniformly for $n\ge100$.
We use the exact coefficient test of \Cref{app:check} on $0\le y\le1/100$.
For $5\le n\le100$ integer moments give a separate finite check, including
the transition order in both ranges.

\subsection{Deletion identities and the Taylor remainder}

In \eqref{eq:integral} take $t=1$, so that $V=(1-yx)/(1-y)$. Define
$R_j=\E V^{n-j}/P_n(1)$ for $0\le j\le n$ in this appendix.
By \eqref{eq:deleteone}, $R_0=1$ and $R_1=1-y\beta_n$.
Integration by parts gives, for $a\ge1$,
\[
   \E V^a=(1-y)^{-a}-\frac{ay}{1-y}\E V^{a-1}.
\]
Eliminate the first term between exponents $n-j+1$ and $n-j$ to get
\begin{equation}\label{eq:Rrec}
 (1-jy) R_{j+1}=(1-y)^2R_{j-1}-(j-1)y(1-y)R_j
                     \qquad(1\le j<n).
\end{equation}
In particular $R_2=1-y$. At $z=t_i$ the linear factor in the integral for
$P_{n-i}(z)$ equals $V$, and its derivative is $(V-1)/t_i$. Hence, for
$i=1,2$ and $0\le k\le n-i$,
\begin{equation}\label{eq:derivs}
 F_i^{(k)}(t_i)=
       \frac{\prod_{a=0}^{k-1}(n-i-a)}{t_i^k}
       \sum_{j=0}^k(-1)^j\binom kj R_{i+j}.
\end{equation}
Taking $k=0,1$ and substituting $R_2,R_3$ gives \eqref{eq:values}.

For $n\ge9$, the two orders $n-i$ are at least seven. By
\Cref{lem:shape}, the cubic Taylor polynomial at $t_i$ is a lower bound on
$[0,1]$, on both sides of $t_i$, since the fourth-order remainder has sign
given by $F_i^{(4)}$. Write $D_{ik}=F_i^{(k)}(t_i)$. It suffices to prove
\begin{align}
 D_{12}/2&>0.235,\qquad D_{13}>0,\label{eq:A1}\\
 D_{22}/2+D_{23}\Delta/6&>\tau \quad
    \text{at }\ \Delta=\frac{2y}{1-y}-\frac{4y}{1-4y},\
                       \frac{2y}{1-y}.\label{eq:A2}
\end{align}
Indeed, the expression in \eqref{eq:A2} is affine in $\Delta=z-t_2$, while
$z-t_1\ge0$ in \eqref{eq:quad1}.

For integer orders $5\le n\le100$ compute $I_0=1$, $I_k=n^k-k I_{k-1}$ for
$1\le k\le n$. Integration by parts gives $I_k=\E(n-x)^k$, and thus
$R_j=(n-1)^j I_{n-j}/I_n$. The function \texttt{levels} in
\texttt{verify.py} checks $0<B_n<1$, $\beta_n<3/5$ throughout this range,
and \eqref{eq:B}, \eqref{eq:A1}, \eqref{eq:A2} from order nine on by
substitution in \eqref{eq:derivs}. For example, the values of $\beta_n$
at $n=5,6,7,8$ are respectively $41/74,17/31,5097/9442,4843/9061$.

\subsection{Reduction of the infinite range to two endpoints}

Suppose $n\ge100$. Let
\[
    M_j=\E x^j(1-yx)^n,\qquad T_j=M_j/M_0 .
\]
We first show $|T_7|\le 16\cdot7!$. For $j=0,7$ the integral over $x\ge n$
has absolute value at most $(n+j)!/n^n$ by $|1-yx|\le x/n$ there. The
ratio of this bound at $n+1$ to that at $n$ is at most
$(n+8)/(2(n+1))<1$, using $(1+1/n)^n\ge2$. Thus the tail is at most
$107!/100^{100}<0.001$. On $[0,1]$ we have
$(1-yx)^n\ge(1-1/n)^n\ge1/4$ (the sequence increases, by differentiating
$s\log(1-1/s)$ for $s>1$). On $[0,n]$ the integrand for $M_0$ is
nonnegative. It follows that
$M_0>1/8-0.001$ and $|M_7|\le7!+0.001$, proving the bound.

Integrating the derivative of $x^j(1-yx)^{n+1}e^{-x}$ for $j=0$ gives
$1/M_0=2+y-yT_1$. Also $\E(1-yx)^{n-1}=1-M_0$ by integration by parts.
Using $R_1$ yields
\begin{equation}\label{eq:betaT}
  \beta_n=(2n-1)-(n-1)/M_0=y+(1-y)T_1 .
\end{equation}
For $j\ge1$ the same derivative integrates to zero, giving
$yT_{j+1}=(2+(j+1)y)T_j-jT_{j-1}$. Rescale to $W_j=y^{j-1}T_j$ for
$j\ge1$. Then
\[
 \begin{aligned}
 W_1&=T_1,\quad W_2=(2+2y)T_1-1,\\
 W_{j+1}&=(2+(j+1)y)W_j-jyW_{j-1}\qquad (j\ge2).
 \end{aligned}
\]
If $W_7=a(y)T_1+b(y)$, then
\begin{equation}\label{eq:W7}
                   T_1=\frac{y^6T_7-b(y)}{a(y)}.
\end{equation}
The coefficient test gives $a(y)>0$ on $[0,1/100]$. The denominator in
\eqref{eq:W7} is independent of $T_7$, so \eqref{eq:betaT},
\eqref{eq:Rrec} and \eqref{eq:derivs} express each required quantity as
an affine function of $T_7$. We check both endpoints $T_7=\pm80640$.

For precision, the comparisons made by \texttt{tail} at each endpoint
are \eqref{eq:B}, \eqref{eq:A1} and
\begin{equation}\label{eq:A3}
 D_{22}/2>1/4-0.32y,\qquad 0<D_{23}<1/4 .
\end{equation}
Here is the denominator clearing used for those seven strict signs. Let
$L=1-y$, $b_*=y a+L(y^6T_7-b)$ and $V_*=a\prod_{j=1}^4(1-jy)$.
Then $\beta_n=b_*/a$ in the endpoint substitution. Use \eqref{eq:Rrec}
to put $R_0,\ldots,R_5$ over the positive denominator $V_*$.
For $D_{ik}$ first divide the alternating numerator sum in \eqref{eq:derivs}
by $y^k$, then multiply by $L^k\prod_{j=0}^{k-1}(1-(i+j)y)$.
The resulting denominator is $V_*(1-(i+1)y)^k$. In \eqref{eq:B} use
$(2b_*-(1+y/2)a)/y^2$ over $a$. In the tests of
$D_{22}-(1/2-0.64y)$ and $1/4-D_{23}$ remove one further factor $y$
from the cleared numerator. Every division by a power of $y$ is exact,
as checked by a zero remainder. The reduced polynomials are positive on
the closed interval including zero. The strict assertions before cancellation
are used only at $y>0$.

Finally $\Delta\ge-2.2y$ in \eqref{eq:A2}, since
$2.2(1-y)(1-4y)+2(1-4y)-4(1-y)>0$ on $[0,1/100]$.
By \eqref{eq:A3}, the left side of \eqref{eq:A2} exceeds
$1/4-(0.32+2.2/24)y\ge \tau$, using $0.32+2.2/24<0.42$ and
$\tau=1/4-0.42y$ here. This proves \Cref{lem:reference}.

\section{Localization of the null vector}\label[appendix]{app:kernel}

This appendix proves \Cref{lem:local}. We work only with its scalar hypotheses.
For the one-deletion estimate we need monotonicity of an upper bound on
$\alpha/m$. For the second-derivative estimate we use the monotonicity
visible in the normalized form \eqref{eq:reverse}.

\subsection{An upper bound from one deletion}

For $0<z\le1$ define $U(z)$ as follows. For $n\ge9$ set
$B=1/2+0.41y$ and use
\begin{equation}\label{eq:U}
 zU(z)=B-\frac{(1-z)[1+z-2zy-(1-y)B]}{(1-2y)(1-zy)}
         -\frac{0.47(1-z)^2}{(1-y)^2(1-zy)^2}.
\end{equation}
For $5\le n\le8$ use the exact expression
\begin{equation}\label{eq:Usmall}
 U(z)=\frac1y\left[\frac{2}{yz}
       \left(1-F_1\left(\frac{1-2yz}{1-yz}\right)\right)-1\right].
\end{equation}
Then $\alpha\le U(m)$. For \eqref{eq:Usmall} this is
\eqref{eq:localinput}. For \eqref{eq:U}, use \eqref{eq:quad1} with
\[
 \Delta=\frac{1-2my}{1-my}-t_1
           =\frac{y(1-m)}{(1-y)(1-my)}\ge0.
\]
After subtracting the constant and linear terms and dividing by $y^2/2$,
use the identity
\[
 (1-y)(1-yB_n)-(1-2y)(1-my)=y[1+m-2my-(1-y)B_n].
\]
This gives $\alpha m$ bounded by the right side of \eqref{eq:U} with
$z=m$ and $B_n$ in place of $B$. It increases with $B_n$, so \eqref{eq:B}
allows the indicated replacement.

For both definitions $U(z)/z$ increases strictly on $(0,1]$. Here are
the precise polynomial tests. Write $U=N/D$. In \eqref{eq:U} use
\[
 D=z(1-2y)(1-zy)^2(1-y)^2.
\]
In \eqref{eq:Usmall} use $D=y^2zP_n(1)(1-yz)^{n-1}$ and
\[
 N=(2-yz)P_n(1)(1-yz)^{n-1}
     -2(1-yz)^{n-1}P_{n-1}\left(\frac{1-2yz}{1-yz}\right).
\]
Both denominators are positive for $0<z\le1$. The polynomial
\begin{equation}\label{eq:Utest}
         \frac{N'\cdot zD-N\cdot(zD)'}{z},
\end{equation}
with derivatives in $z$, has positive Bernstein coefficients on
$[0,1]\times[0,1/9]$ in $(z,y)$ for the large orders, and on $[0,1]$ for
each fixed small order. The division by $z$ is exact. This proves the
monotonicity by the quotient rule. Consequently if $m\le z\le1$ then
\begin{equation}\label{eq:amp}
            0\le\alpha/m\le U(z)/z,\qquad 0\le\alpha\le U(z).
\end{equation}

\subsection{A rational test for the second-derivative estimate}

At fixed $y,M$, we can replace $\alpha$ in \eqref{eq:reverse} by any larger
$A<1$ for which $(1+Ay)My<1$. Indeed,
$\alpha/(1+\alpha y)$ and $w$ increase, so the left side decreases.
On the right, $\beta$, $w$, $\Omega$ and $\alpha/\beta$ all increase.
For bounding $\Omega$ we use the identity
\[
     \frac{2\beta}{1-w}-\frac1{1-y}
         =\frac{y[\alpha+M-1+\alpha y(M-1)]}{(1-y)(1-w)} .
\]

Consider a closed rectangle $a\le y\le b$, $L\le M\le R$, where
$0\le a\le b<1/3$ and $1\le L\le R$. Given such an upper bound $A$ on
$\alpha$, put $w_+=(1+Ab)bR<1$ and
\begin{equation}\label{eq:rect}
\begin{aligned}
 X&=1-\frac{A}{(1+Aa)L}-\frac{w_+}{1-w_+},
 &Y&=\frac{(1+Ab)(1-aL)w_+}{2(1-w_+)^2},\\
 Z&=\frac{2(1-3a)A}{(1+Aa)(1-bR)},
 &u&=\frac{1}{1-b},\\
 V&=\frac{b[A+R-1+Ab(R-1)]}{(1-b)(1-w_+)} .
\end{aligned}
\end{equation}
On replacing $\alpha$ by $A$, the left side of \eqref{eq:reverse} is at
least $X$. The two terms on the right are at most $\sqrt Y$ and
$\sqrt{Z(u+\sqrt V)}$, respectively, by taking separate upper bounds for
each numerator factor and lower bounds for the positive denominators.
The argument applies unchanged for $a=b$. The value $a=0$ refers only
to a closed enclosure of positive $y$.

To exclude a rectangle we prove the strict reverse inequality
\begin{equation}\label{eq:separate}
               X>\sqrt Y+\sqrt{Z(u+\sqrt V)} .
\end{equation}
All computations are rational. Check $Y,Z,V\ge0$, $u>0$ and define
\[
       D=X^2+Y-Zu,\qquad G=D^2-4X^2Y-Z^2V.
\]
The sufficient tests are
\begin{equation}\label{eq:safe}
  X>0,\qquad X^2>Y,\qquad D>0,\qquad G>0,\qquad
  G^2>16 X^2YZ^2 V.
\end{equation}
Indeed the last two imply $G>4XZ\sqrt{YV}$. Hence
$D^2>(2X\sqrt Y+Z\sqrt V)^2$, and $D>0$ implies
$(X-\sqrt Y)^2>Z(u+\sqrt V)$. The first two tests ensure
$X-\sqrt Y>0$. This proves \eqref{eq:separate} even when one of the
radicands vanishes. In particular, a negative left side can never be
used to exclude a rectangle by squaring.

\subsection{All orders from nine on}

The upper bound in \eqref{eq:amp} with $z=1$ gives
$\alpha/m\le B$. If $M\ge2$, \eqref{eq:spread} would imply
\[
      \alpha/m\ge\frac1{2-2y}>\frac12+0.41y,
\]
a contradiction. The denominator in \eqref{eq:spread} is positive since
$M+(n-1)m\le n$. On $[0,1/9]\times[1,2]$, the two polynomials
$h-0.67$ and $0.88-h$ have positive Bernstein coefficients.
It remains to exclude $m\le h$ on this rectangle.

For a subrectangle as in \eqref{eq:rect} define
\begin{align*}
 z&=\max\{h(a,L),h(a,R)\},\qquad B_+=1/2+0.41b,\\
 c_-&=1+z-2zb-(1-a)B_+,\\
 A_+&=\frac1z\left[B_+
      -\frac{(1-z)c_-}{(1-2a)(1-za)}
      -\frac{0.47(1-z)^2}{(1-a)^2(1-za)^2}\right].
\end{align*}
The function $h$ decreases with $y$ and is convex in $M$ because
$0.205-1.46y>0$. Thus $m\le h$ implies $m\le z$. We check $0<z<1$ and
$c_->0$ on each rectangle. In \eqref{eq:U}, $B\le B_+$, the bracket in
the first numerator is at least $c_-$, and the two denominators are at
most their values at $a$. Hence $U(z)\le A_+$.

The check starts with $[0,1/9]\times[1,2]$ at depth zero and applies the
following rules in order.
\begin{enumerate}
 \item If $2A_+<z(L-1)$, exclude the rectangle by
 $\alpha/m\le A_+/z$ and \eqref{eq:spread}.
 \item Otherwise $A_+\ge0$. Use $A=\min\{A_+,B_+\}$ in \eqref{eq:rect},
 justified by \eqref{eq:amp} and $\alpha\le B_n\le B_+$. If
 \eqref{eq:safe} holds, exclude the rectangle.
 \item If neither test succeeds, bisect the $M$ interval at even depth
 and the $y$ interval at odd depth. Check both closed halves.
\end{enumerate}
The exact evaluation in \texttt{large\_kernel} gives 83 leaves by the
first rule and 218 by the second, with maximum depth 12. The full binary
tree has 300 internal nodes. As the children at every split cover the parent,
the 301 leaves prove $m>h$ throughout the required range.

\subsection{Orders five through eight}

Set $h=18/25$ and $A=U(h)$ using \eqref{eq:Usmall}. Suppose $m\le h$.
For $n=5$, $A<0$ contradicts \eqref{eq:amp}. For $n=6,7,8$ the checks give
$0<A<0.084$. Since $\alpha/m\le A/h$, \eqref{eq:spread} gives
\[
       \frac{M-1}{2-yM}\le A/h,\qquad
       M\le R:=\frac{2A+h}{h+Ay}.
\]
For each order use \eqref{eq:rect} with $a=b=1/n$, $L=1$ and this $R$.
We have $1<R<K_n$, $w_+<1$, and all tests in \eqref{eq:safe} hold.
This proves $m>h$.

Finally, $M\ge K_n$ would imply $m\le z:=1-(K_n-1)/(n-1)$ by the sum
condition. Equations \eqref{eq:spread} and \eqref{eq:amp} would give
\[
       K_n-1\le [2-y(K_n+h)]\,U(z)/z .
\]
The strict reverse holds in each of the four orders. These substitutions
are performed by \texttt{low\_kernel}. This proves \Cref{lem:local}.

\section{The upper chord and the endpoint inequality}\label[appendix]{app:chord}

We prove \Cref{lem:chord}. The task is to bound a rational function $H$
without solving the implicit inequality for $c$. After specifying the
polynomials below, all signs follow from one coefficient transformation,
described in \Cref{app:check}.

Write $H=N/E$ with $E>0$. For fixed $y$ and $M$ define the four polynomials
\[
   A_1=\frac{N(M,M)}{M-1},\quad B_1=E(M,M),\quad
   A_0=N(M,h),\quad B_0=E(M,h).
\]
Extra parameters in $N,E$ remain fixed in these substitutions. The first
division is polynomial division with zero remainder, also at $M=1$ by
extension. It is valid because of \eqref{eq:zeroH} and the formulas below,
and is checked symbolically. For $M>1$, multiplying \eqref{eq:gap} by the
positive number $(1-y)B_1B_0$ gives the equivalent test
\begin{equation}\label{eq:testgap}
 \mathcal G=2M(M-h) B_1 B_0
   -(1-y)\big[(1-h-y(M-h))A_1B_0+A_0B_1\big]>0 .
\end{equation}
We test this polynomial even on the face $M=1$. In the matrix argument that
face was handled by equality in the Rayleigh quotient.

\subsection{The quadratic comparison for large orders}

For $n\ge9$ put $\nu=(B_n-1/2)/y$. Restrict temporarily to $y>0$ and let
\[
\begin{array}{lll}
 L=1-y, & J_0=M+Q, & G=1-yJ_0,\\
 W=J_0L+2yMQ, & T=2G-J_0 L+2yMQ, & b=2(1-3y),\\
 \multicolumn{3}{l}{a=L^2\big[1-3y+yL(1/2+\nu y)\big].}
\end{array}
\]
Then $d=a/b$, $S+c_*=yW/L$, $z(c_*)-t_2=yT/(LG)$.
At the reference point we have
\[
  \psi'(c_*)= f(z(c_*)) + \frac{S+c_*}{G} f'(z(c_*)).
\]
Use $E=bL^3G^2\psi'(c_*)$. In the numerator of \eqref{eq:Hdef} the
contribution from the constant part $1-y$ of $f$ combines with the other
two terms to give
\[
       S-\tfrac12y^2(M-Q)^2-(S+c_*)(1-y)=\tfrac12 y^2 J_0(2-J_0).
\]
It follows that
\begin{align}
 N&=\frac{\tfrac12J_0(2-J_0)bL^3G^2-WaTLG-W\tau yT^2 b}{y},
                       \label{eq:highN}\\
 E&=bL^4G^2+a y(T+W)L^2G+\tau y^2 T(T+2W)bL .\label{eq:highE}
\end{align}
At $y=0$ the numerator of \eqref{eq:highN} is
$J_0(2-J_0)-J_0(2-J_0)=0$. The checker removes the full factor $y^3$
in \eqref{eq:Hdef} after clearing denominators and verifies divisibility.
Hence $N$ is polynomial on each interval of linearity of $\tau$.
The factors $L,G,b$ are positive throughout both boxes below.

For the sign tests take $1\le M\le2$, $0.67\le Q\le2$,
$0.35\le\nu\le0.41$, and
\[
\begin{array}{c|cc}
 &0\le y\le 1/20 &1/20\le y\le1/9\\ \hline
 \tau &1/4-0.42y &0.229
\end{array}
\]
The two definitions agree at $1/20$. On each closed box the tests of
\texttt{high\_chord} and \texttt{chord} are positivity of $E$,
$\mathcal G$ from \eqref{eq:testgap} with $h$ from \eqref{eq:h}, and
\begin{equation}\label{eq:convex}
       \mathcal V=(N''E-NE'')E-2(N'E-NE')E',
\end{equation}
where the derivatives are in $Q$. Since $\mathcal V=E^3\partial_Q^2H$,
these signs prove convexity in $Q$ and the strict endpoint comparison.
In particular, convexity applies on $[h,M]$ by the bounds on $h$ in
\Cref{app:kernel}. This proves \eqref{eq:chord} and \eqref{eq:gap}
for $n\ge9$.

\subsection{The four smaller orders}

Fix $5\le n\le8$. Put $k=n-2$, $w_0=1-S$, $v=1-2S+c_*$.
On the rectangle $1\le M\le K_n$, $h\le Q\le K_n$, the coefficient tests
give $v>0$ and $w_0-v>0$. Thus $z(c_*)=v/w_0$ lies strictly between zero
and one. This check is needed because $z(0)$ can be negative.
Define the homogeneous evaluations
\[
  Z=w_0^kP_k(v/w_0),\qquad R=w_0^{k-1}P_k'(v/w_0).
\]
To compute them we group permutations by the number of moved indices to obtain
\begin{equation}\label{eq:derange}
  P_k(z)=\sum_{j=0}^k\binom kj D_j\left(\frac{-z}{k-1}\right)^j,
 \qquad D_0=1,\quad D_1=0,\quad D_j=(j-1)(D_{j-1}+D_{j-2}) .
\end{equation}
Here $D_j$ counts derangements of $j$ symbols. For the recurrence, choose
the image of the first symbol, then distinguish a two-cycle from a longer
cycle in which the first symbol can be removed.

Multiplying numerator and denominator in \eqref{eq:Hdef} by
$P_n(1)w_0^k$ gives
\begin{align}
 N&=\big[S-\tfrac12y^2(M-Q)^2\big]P_n(1)w_0^k-(S+c_*)Z,
                                      \label{eq:lowN}\\
 E&=y^3[Z+(S+c_*)R].\label{eq:lowE}
\end{align}
We test positivity of $E$ and \eqref{eq:testgap} on the indicated rectangle.
For the remaining inequality put $Q=h+t(M-h)$, $0\le t\le1$. The chord
minus $H$, multiplied by $B_0B_1 E(M,Q)$, vanishes at $t=0,1$.
The polynomial
\begin{equation}\label{eq:smalltest}
 \mathcal W=
 \frac{\big[(1-t)A_0 B_1+t(M-1)A_1B_0\big]E(M,Q)
                        -N(M,Q)B_0B_1}{t(1-t)}
\end{equation}
is positive on $[1,K_n]\times[0,1]$. The functions \texttt{low\_chord}
and \texttt{chord} check both exact divisions and the coefficient signs.
Thus the chord bounds $H$ on the open interval and agrees with it at both
ends. This proves \Cref{lem:chord}.

\section{Exact certificates and independent reconstruction}\label[appendix]{app:check}

The proof needs only elementary integer and rational operations. The file
\texttt{verify.py} computes all the signs, including the rectangle cover
and the finite-order comparisons. It then compares a summary to
\texttt{certificate.json}. The file is a record of the computation and
supplies no assumptions to the sign tests. The algorithm below specifies
how to reproduce them without the code.

\subsection{Coefficient certificate on a closed box}

Suppose a polynomial $p$ has degree at most $d$ in a coordinate $z$ on
$[a,b]$. Make the substitution $z=(a+bT)/(1+T)$ and multiply by
$(1+T)^d$. On powers the map is
\begin{equation}\label{eq:transform}
 z^k\longmapsto(a+bT)^k(1+T)^{d-k}.
\end{equation}
Apply this in each coordinate independently. The resulting coefficients
divided by the respective products of binomial coefficients
$\prod_j\binom{d_j}{i_j}$ are the ordinary tensor Bernstein coefficients
on the box. For the univariate basis conversion see also
Titi and Garloff~\cite[(3)--(4)]{TG}. Indeed, writing $s=T/(1+T)$ turns
$T^i/(1+T)^d$ into $s^i(1-s)^{d-i}$. The Bernstein basis functions
$\binom di s^i(1-s)^{d-i}$ are nonnegative and sum to one, including
at $s=0,1$. Thus the minimum coefficient bounds the polynomial from below
on the entire closed box. A constant coordinate needs no transformation.

For explicit reproduction, start with the rational monomial coefficients
of each test polynomial after the indicated exact divisions. In coordinate
$j$ replace the coefficient at exponent $k$ by its contributions to exponents
$i=0,\ldots,d_j$, with multipliers
\[
     \sum_{\ell=0}^k \binom k\ell a^{k-\ell}b^\ell
                                \binom{d_j-k}{i-\ell}.
\]
We take out-of-range binomial coefficients to be zero. Add contributions
at equal exponents and proceed to the next coordinate. The implementation
uses common positive denominators and takes the actual degree in each
coordinate. It checks every coefficient, including missing monomials
interpreted as zeros. All coefficients tested here are strictly positive.

\begin{table}[ht]
\centering
\caption{Direct coefficient checks. Each polynomial is tested on one closed
box. The last two rows repeat the indicated tests for each order or each
piece of $\tau$. Finite substitutions and the 301 leaves of the rectangle
cover are separate.}
\label{tab:cert}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Test group & Polynomials & Coefficients\\
\midrule
Moment denominator, shift and endpoint tests (\Cref{app:curve}) &16&212\\
Derivative in \eqref{eq:Utest} and two bounds on $h$, $n\ge9$ &3&84\\
Derivative, $v$, $w_0-v$, $E$, $\mathcal W$, $\mathcal G$, $5\le n\le8$ &24&862\\
$E$, $\mathcal V$, $\mathcal G$ for the two pieces of $\tau$ &6&16,020\\
\midrule
Total&49&17,178\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent interpolation}

The file \texttt{interpolate.py} independently reconstructs
$\mathcal V,\mathcal G$ in the two large-order boxes and
$\mathcal W,\mathcal G$ in the four small orders. It starts with the
definition \eqref{eq:Hdef}, using \eqref{eq:integral} for the small curves
and \eqref{eq:Rrec} for the large-order slope. It uses
$E=bL^3G^2\psi'(c_*)$ in the large orders and
$E=y^3P_n(1)w_0^k\psi'(c_*)$ in the small ones.
For \eqref{eq:convex} it substitutes $Q+\epsilon$ in $H$ modulo
$\epsilon^3$ and multiplies the coefficient of $\epsilon^2$ by $2E^3$.
For \eqref{eq:testgap} it evaluates the difference between the right and
left sides of \eqref{eq:gap}, multiplied by $(1-y)B_1B_0$.
For \eqref{eq:smalltest} it uses the corresponding chord difference
multiplied by $B_0B_1 E(M,Q)/[t(1-t)]$.

We use the following degree bounds for interpolation.
\[
\begin{array}{lll}
 \text{Polynomial} &\text{Coordinates}&\text{Degree bounds}\\ \hline
 \mathcal V &(y,M,Q,\nu)&(28,8,6,3)\\
 \mathcal G\ (n\ge9)&(y,M,\nu)&(25,16,2)\\
 \mathcal W &(M,t)&(5k+3,k+2)\\
 \mathcal G\ (5\le n\le8)&M&4k+4
\end{array}
\]
To verify these bounds, \eqref{eq:highN} and \eqref{eq:highE} have
multidegrees at most $(8,4,4,1)$ and $(10,2,2,1)$, respectively.
The two $Q$ derivatives reduce the combined $Q$ degree by two.
Substitution of $h$ for $Q$ adds at most one degree in $y$ and two in $M$
per power of $Q$. Substitution of $M$ for $Q$ adds one degree in $M$
per power. The products in \eqref{eq:testgap} now give the second row.
For \eqref{eq:lowN} and \eqref{eq:lowE} the separate degrees in $M,Q$
are at most $k+2$ and $k$. The substitution $Q=h+t(M-h)$ makes these
bounds $2k+4$ and $2k$ in $M$ and preserves them in $t$.
For the chord, a sharper bound of $2k+2$ in $M$ for the substituted $N$
follows because $S$ and $w_0$ are linear and $v,c_*$ are quadratic in $M$.
The same applies to $N(M,M)$. Multiplication in
\eqref{eq:smalltest} and \eqref{eq:testgap} gives the last two rows.

In each coordinate of degree bound $d$ use the affine parameter
$s=(z-a)/(b-a)$ and evaluate at $s=j/(d+2)$ for $1\le j\le d+1$.
These interior nodes avoid the removable singularities. Tensor-product
Lagrange interpolation reconstructs the power coefficients exactly.
For example the basis polynomial for node $j$, multiplied by $d!$, is
\[
 (-1)^{d+1-j}\binom d{j-1}
           \prod_{\substack{1\le r\le d+1\\r\ne j}}((d+2)s-r).
\]
After discarding identically zero highest powers, convert $s^k$ to degree
$d'$ Bernstein coefficients $\binom ik/\binom{d'}k$ for $0\le i\le d'$,
where $d'$ is the actual degree. This identity follows by factoring out
$s^k$ from the binomial expansion of $s^k(s+1-s)^{d'-k}$.

The 12 reconstructions use 18,180 grid points in total. The second program
also compares two extra evaluations per polynomial and the degrees, minima
and digests of the normalized coefficient arrays with the first computation.
The signs are verified on the reconstructed arrays themselves. The extra
evaluations and digest comparisons only help detect implementation errors.

\subsection{Scope of additional checks}

The optional program \texttt{gram.py} computes with Gaussian integers for
two regular simplices and two nonreal examples with nonuniform null vectors,
in orders five and six. It tests the adjoint, deletion and conjugation
identities, restricting stationary formulas to the simplices.
The supplementary Lean files verify selected algebraic implications and
closed arithmetic tests for moments, rectangle subdivision and coefficient
signs. The interpretation of those arithmetic expressions, including the
packed integer computation described in the accompanying notes, is
mathematical. Neither these local checks nor the examples formalize
the extremal argument or the induction. The main computation is the
rational procedure of \Cref{app:curve,app:kernel,app:chord} and
\Cref{tab:cert}.

\section{A sharp remainder for normalized projections}\label[appendix]{app:projection}

Schubr~\cite[Theorem~12.1]{Schubr} treats normalized projections in order
eight. Here we combine the least-support argument of Wu and Peng~\cite[p.~29,
proof of (7.2)]{WP} with the strict decrease of $p_n=P_n(1)$ in \Cref{lem:tangent}.

For a unit vector $v\in\C^n$ put $x_i=|v_i|^2$ and assume that
$\max_i x_i<1$. With $D=\operatorname{diag}(1-x_i)$ define
\[
   A_v=D^{-1/2}(I-vv^*)D^{-1/2},\qquad
   V_n(x)=\sum_{i<j}(x_i-x_j)^2(1-x_i-x_j).
\]
Thus $A_v$ has unit diagonal and null vector $D^{1/2}v$.

\begin{proposition}\label{prop:projection}
For $n\ge3$ the constant
\[
  c_n=\min_{2\le r<n}
       \frac{r^2(1-1/r)^r(p_r-p_n)}{(r-1)(n-r)}
\]
is positive, and
\begin{equation}\label{eq:project}
    (\per A_v-p_n)\prod_{i=1}^n(1-x_i)\ge c_n V_n(x).
\end{equation}
The constant $c_n$ is best possible. We also have $\per A_v\le2$, and
$\per A_v=p_n$ holds precisely when every $x_i=1/n$.
\end{proposition}
\begin{proof}
A symmetric multiaffine polynomial on the closed probability simplex is
minimized at a point uniform on its support. Indeed, take a minimizer of
least support. With all but two coordinates fixed, the polynomial has form
$C_0+C_1(a+b)+C_2ab$. If $a,b$ are positive and unequal, $ab$ is interior
to its range at fixed sum. Minimality forces $C_2=0$, so replacing the pair
by $(a+b,0)$ contradicts least support.

Let $e_j$ be the elementary symmetric polynomial of degree $j$, with
$e_0=1$. Expanding the permanent of the rank-one perturbation gives
\[
   N(x)=\per(I-vv^*)=\sum_{j=0}^n(-1)^j j!\, e_j(x),\qquad
   d(x)=\prod_i(1-x_i),\qquad \per A_v=N(x)/d(x).
\]
The identity $\sum_i x_i=1$ also gives
\[
 V_n(x)=(n-2)\sum_{i<j}x_ix_j(x_i+x_j)-6e_3(x)
                =(n-2)e_2(x)-3n e_3(x).
\]
For the first equality expand $1-x_i-x_j=\sum_{k\ne i,j}x_k$.
For the second expand $e_2(x)\sum_i x_i$.
Hence $N-p_n d-c_n V_n$ and $2d-N$ are symmetric multiaffine on the
simplex, including its vertices where $N=d=V_n=0$.

At a uniform support of size $r\ge2$, a permutation and phase changes give
$Y_r(1)\oplus I_{n-r}$. Thus $d=(1-1/r)^r$, $N=dp_r$ and
$V_n=(r-1)(n-r)/r^2$. Since $p_2=2$ and $p_r$ decreases strictly,
$c_n>0$ and both polynomials are nonnegative at all these points, hence
everywhere. A minimizing $r$ in $c_n$ gives equality in \eqref{eq:project}
with $V_n>0$, proving sharpness.

With at least three positive coordinates all weights $1-x_i-x_j$ are
positive. With just two, pairing either with a zero coordinate contributes
strictly. Thus $V_n=0$ only at the uniform point, as required.
\end{proof}

\end{document}